\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[letterpaper,margin=0.96in,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\tc}{tc}\DeclareMathOperator{\tp}{tp}
\title[The Erd\H{o}s, Ordman and Zalcstein question]{A Solution to the Erd\H{o}s, Ordman and Zalcstein\\ Question on Threshold Covers and Partitions}
\author{C. M. Hong}\address{Orchestration AI, Inc.}\date{30 December 2026\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25774637}{10.5281/zenodo.25774637}}
\begin{document}
\begin{abstract}
In 1987 Erd\H{o}s, Ordman and Zalcstein asked whether the minimum number of threshold graphs partitioning the edges of a graph can exceed $3/2$ times the minimum number covering them. We prove that the ratio is unbounded even when two graphs suffice for a cover. For $n\ge4$, the largest partition number among $n$-vertex graphs with covering number two lies between $\sqrt n-3/2$ and $\lceil\sqrt{8n}\rceil$. We prove that eight vertices are necessary and sufficient for the two numbers to differ. A twenty-vertex example gives a gap of $3n/20$ under disjoint union. We also disprove the authors' assertion that all but two single-edge deletions from their ten-vertex graph give both numbers equal to three. Four further deletions give two. The proofs and finite certificates are verified in Lean~4.
\end{abstract}
\maketitle

\section{The question}
A threshold graph has integer weights $w(v)$ and an integer threshold $\theta$ such that distinct vertices $u,v$ are adjacent exactly when $w(u)+w(v)\ge\theta$. For a finite simple graph $G$, let $\tc(G)$ be the fewest threshold subgraphs covering $E(G)$, and let $\tp(G)$ be the fewest partitioning $E(G)$. The former is also called the threshold dimension \cite{CH,MP}. We use spanning subgraphs, assigning sufficiently negative weights to any additional isolated vertices.

Erd\H{o}s, Ordman and Zalcstein \cite[pp.~153--154]{EOZ} gave a ten-vertex graph with $\tc=2$ and $\tp=3$. They asked how large the ratio $\tp/\tc$ could be and, in particular, whether it could exceed $3/2$. They also asked how large a linear difference the two parameters admit. For the ratio, even the smallest covering number that allows a difference already gives unbounded growth.

\begin{theorem}\label{main}
For $n\ge4$, let $F(n)$ be the maximum of $\tp(G)$ over graphs on $n$ vertices with $\tc(G)=2$. Then
\[
 \sqrt n-\frac32\ \le\ F(n)\ \le\ \left\lceil\sqrt{8n}\right\rceil .
\]
In particular, the largest ratio for covering number two has order $\sqrt n$.
\end{theorem}

The lower bound uses a split graph in which two threshold graphs cover the same large clique. In a partition each clique edge can be used only once. The upper bound turns this restriction into an edge assignment by ordering the vertices of a clique in two ways.

\section{A clique with a missing matching}
For $m\ge2$, let $G_m$ have a clique $X=\{x_0,\ldots,x_{m-1}\}$ and an independent set $Y=\{y_0,\ldots,y_{m-1}\}$. Join $x_i$ to $y_j$ exactly when $i\ne j$. This is the familiar thick spider with empty head.

\begin{proposition}\label{low}
For every $m\ge2$ we have $\tc(G_m)=2$. If $G_m$ has a partition into $t$ threshold graphs, then
\begin{equation}\label{pack}
 m\le 2t+\binom{t}{2},\qquad
 (2t+3)^2\ge 8m+9.
\end{equation}
\end{proposition}
\begin{proof}
Give both graphs threshold $4m$. The weights in the following table put the entire clique in both graphs and split the cross edges according to their direction.
\begin{center}
\begin{tabular}{@{}lccc@{}}\toprule
 & $w(x_i)$ & $w(y_j)$ & condition for $x_i y_j$\\\midrule
 First & $3m+i$ & $m-1-j$ & $i>j$\\
 Second & $4m-i$ & $j-1$ & $i<j$\\\bottomrule
\end{tabular}
\end{center}
No single threshold graph contained in $G_m$ can contain both $x_i y_j$ and $x_j y_i$ for $i\ne j$. Adding their weight inequalities contradicts the strict inequalities for $x_i y_i$ and $x_j y_j$.

In part $p$ of a partition call $v$ \emph{heavy} if $2w_p(v)\ge\theta_p$. Heavy vertices form a clique, and every edge has a heavy endpoint. At most one vertex of $Y$ can be heavy in each part. Discard the at most $t$ indices $i$ for which $y_i$ is ever heavy. Let $I$ be the remaining indices. If $|I|\le1$, then $m\le t+1\le 2t$.

Otherwise, for $i\in I$ let $S_i$ consist of the parts in which $x_i$ is heavy. For $j\in I\setminus\{i\}$, the part containing $x_i y_j$ belongs to $S_i$. Thus $S_i$ is nonempty. No two such sets have the same singleton value, since that part would contain both opposite cross edges. Also $|S_i\cap S_j|\le1$ for $i\ne j$, since each common part contains $x_ix_j$. Hence at most $t$ sets are singletons, and from each larger set we can choose a pair that occurs in no other set. Including discarded indices proves \eqref{pack}.
\end{proof}

For $n\ge4$ and $m=\lfloor n/2\rfloor$, add one isolated vertex if necessary. Restriction preserves threshold graphs, so the covering number remains two and the partition lower bound persists. Since $8m+9\ge4n$, this proves the lower bound in Theorem~\ref{main}. More explicitly, for any positive integer $B$, taking $m>4B+\binom{2B}{2}$ forces $\tp(G_m)/\tc(G_m)>B$.

\section{From a two-graph cover to a partition}
\begin{lemma}\label{nest}
Suppose a graph splits into a clique $H$ and an independent set $L$. If the sets $N(h)\cap L$, $h\in H$, are nested by inclusion, the graph is threshold.
\end{lemma}
\begin{proof}
Order $H$ so that the sets decrease by inclusion. For $z\in L$ its neighbours form the initial segment of length $d(z)$. With $N$ one more than the number of vertices, give the $i$th clique vertex weight $2N-i$, starting at $i=1$, and give $z$ weight $d(z)$. Threshold $2N$ works.
\end{proof}

\begin{lemma}\label{block}
Let $r\ge1$ and $k\ge0$ be integers. A sequence of fewer than $(k+1)r$ numbers can be partitioned into at most $k$ nonincreasing subsequences of length $r$ and at most $r-1$ nondecreasing subsequences of arbitrary length.
\end{lemma}
\begin{proof}
Repeatedly remove a nonincreasing subsequence of length $r$ while one exists. This takes at most $k$ steps. In the remainder, label each term by the maximum length of a nonincreasing subsequence ending there. The labels range from $1$ to $r-1$. If an earlier term is at least a later term, the later label is strictly larger. Thus each label class is increasing. For $r=1$ the remainder is empty.
\end{proof}

\begin{proposition}\label{up}
If $G$ has $n\ge1$ vertices and $\tc(G)\le2$, then for every integer $r\ge1$,
\[
 \tp(G)\le 2r+\lfloor n/r\rfloor .
\]
In particular, $\tp(G)\le\lceil\sqrt{8n}\rceil$.
\end{proposition}
\begin{proof}
Write $G=T_1\cup T_2$, allowing an empty graph. Use weights $w_1,w_2$ and thresholds $\theta_1,\theta_2$. Let $X$ consist of the heavy vertices in $T_2$. It is a clique. Every edge outside $X$ belongs to $T_1$.

Order $X$ by increasing $w_1$, breaking ties arbitrarily. Apply Lemma~\ref{block} to the sequence of $w_2$ values with $k=\lfloor n/r\rfloor$. Write $C_1,\ldots,C_I$ for the nondecreasing classes and call each of the remaining subsequences a block. There are at most $k$ blocks. Number the positions in each block from $1$ to $r$ in the order on $X$. Along a block, $w_1$ is nondecreasing and $w_2$ is nonincreasing.

Use the following parts, ignoring any empty ones.
\begin{enumerate}
\item Put all edges with both ends outside $X$ in one part.
\item Put each edge meeting a class $C_i$ in the part of the first such class.
\item For each position $p$, put together all edges between block vertices at position $p$ and all edges $xz\in T_1$ with $x$ at position $p$ and $z\notin X$.
\item For each block $D$, take its internal edges, all edges $xz\in T_2\setminus T_1$ with $x\in D$ and $z\notin X$, and all edges from a vertex of $D$ to a vertex of another block at a strictly larger position.
\end{enumerate}
For two vertices in different blocks, equal positions put their edge in (3), and unequal positions put it in the block of the earlier position in (4). Edges from a block to the outside of $X$ go to (3) whenever both graphs contain them. This accounts for each edge exactly once.

Part (1) is a restriction of $T_1$ with isolated vertices added. For (2), take $C_i$ as the clique in Lemma~\ref{nest}. For each $h\in C_i$ the neighbours in $X\setminus C_i$ are exactly $X\setminus(C_1\cup\cdots\cup C_i)$. Neighbours outside $X$ increase by inclusion because both weights are nondecreasing.

In (3) the vertices at position $p$ form a clique. Their other neighbours are ordered by $w_1$. In (4) the clique is $D$. Moving to an earlier position preserves adjacency to a larger position in a different block. It also preserves both inequalities
\[
 w_1(x)+w_1(z)<\theta_1,\qquad w_2(x)+w_2(z)\ge\theta_2.
\]
In each case every edge meets the indicated clique, so its complement is independent. Lemma~\ref{nest} applies. The count is at most $1+(r-1)+r+k=2r+k$.

For the rounding, put $u=\lceil\sqrt{8n}\rceil$ and $r=\lfloor(u+2)/4\rfloor$. Then $u\ge3$, $r\ge1$, $2r\le u$ and $-2\le u-4r\le1$. Hence
\[
 8r(u-2r+1)=u^2+8r-(u-4r)^2>u^2\ge8n .
\]
Thus $\lfloor n/r\rfloor\le u-2r$, proving the assertion and completing Theorem~\ref{main}.
\end{proof}

\begin{corollary}\label{grid}
For the split graphs above, $\tp(G_m)\le 2\lceil\sqrt m\rceil$.
\end{corollary}
\begin{proof}
Use the two rows of the table in Proposition~\ref{low} in that order. The set $X$ is the clique of $G_m$. Put its vertices in consecutive blocks of size $r=\lceil\sqrt m\rceil$, allowing a shorter final block. The second weight decreases throughout. Only parts (3) and (4) are needed, with at most $r$ positions and $r$ blocks.
\end{proof}

\section{The minimum order and a linear gap}
\begin{theorem}\label{finite}
The smallest order of a graph with $\tp>\tc$ is eight. The following partition numbers are exact.
\begin{center}\normalfont
\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
$m$ & 2&3&4&5&6&7&8&9&10\\\midrule
$\tp(G_m)$ & 2&2&3&3&3&4&4&4&5\\\bottomrule
\end{tabular}
\end{center}
For every positive integer $q$, the disjoint union of $q$ copies of $G_{10}$ has $n=20q$ vertices, $\tc=2q$ and $\tp=5q$. Consequently $\tp-\tc=3n/20$.
\end{theorem}
\begin{proof}
The finite steps below use the certificates in the companion archive. Each upper bound in the table is witnessed by integer weights with threshold zero. For every pair of distinct vertices, the checker counts the parts meeting the threshold and requires exactly one for an edge and zero for a nonedge.

For the lower bounds, restriction to the first $m$ matched pairs gives monotonicity in $m$. Proposition~\ref{low} gives the lower bound two. It remains to exclude $(m,t)=(4,2),(7,3),(10,4)$. We explain below why the symmetry condition preserves every possible partition up to relabelling.

The two panels give the five parts of $G_{10}$ at threshold zero. Combine rows with the same part number to obtain the weights on all twenty vertices.
\begin{center}
\small\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{0.96}
\begin{tabular}{@{}c|*{10}{r}@{}}
\toprule
Part & $x_0$ & $x_1$ & $x_2$ & $x_3$ & $x_4$ & $x_5$ & $x_6$ & $x_7$ & $x_8$ & $x_9$\\\midrule
1 & $11$ & $2$ & $4$ & $15$ & $-20$ & $-19$ & $-18$ & $-17$ & $-10$ & $-9$\\
2 & $5$ & $-13$ & $-20$ & $-7$ & $2$ & $8$ & $16$ & $14$ & $-19$ & $-18$\\
3 & $-20$ & $10$ & $-12$ & $-11$ & $13$ & $-19$ & $-18$ & $-17$ & $-16$ & $2$\\
4 & $-20$ & $-7$ & $3$ & $-19$ & $-18$ & $8$ & $-17$ & $-16$ & $-15$ & $-14$\\
5 & $-20$ & $-16$ & $8$ & $-19$ & $-15$ & $-12$ & $-7$ & $2$ & $17$ & $13$\\
\midrule
Part & $y_0$ & $y_1$ & $y_2$ & $y_3$ & $y_4$ & $y_5$ & $y_6$ & $y_7$ & $y_8$ & $y_9$\\\midrule
1 & $-14$ & $-13$ & $-12$ & $-16$ & $-1$ & $-8$ & $-7$ & $-6$ & $-3$ & $-5$\\
2 & $-12$ & $-1$ & $-4$ & $-3$ & $-11$ & $-10$ & $-17$ & $-15$ & $-6$ & $-9$\\
3 & $-9$ & $-15$ & $-8$ & $-7$ & $-14$ & $-6$ & $-5$ & $-4$ & $-1$ & $-3$\\
4 & $-2$ & $-13$ & $-12$ & $-11$ & $-6$ & $-10$ & $-5$ & $-4$ & $-9$ & $-1$\\
5 & $-11$ & $-6$ & $-10$ & $-5$ & $-9$ & $-4$ & $-1$ & $-3$ & $-18$ & $-14$\\
\bottomrule
\end{tabular}
\end{center}
For each unordered vertex pair and part, record whether the part contains the edge. Each edge occurs once and nonedges never occur. Record the heavy vertices as well. Two heavy endpoints force an edge, and an edge requires a heavy endpoint. For distinct $a,b,c,d$ in any one part, require
\[
 ab,cd\text{ present}\quad\Longrightarrow\quad
 ac\text{ or }bd\text{ present},\qquad ad\text{ or }bc\text{ present}.
\]
Each conclusion follows separately by adding weight inequalities. Pad to four positions with empty parts having all vertices light. Sort the matched pairs by the four heavy indicators of $x_i$ followed by the four of $y_i$, in nonincreasing lexicographic order, allowing ties. This is legitimate because a simultaneous permutation of the two index sets preserves $G_m$. In a comparison, a later bit can violate the order only if an earlier bit differs.

Lean verifies that every partition gives a satisfying assignment after sorting, and checks an LRAT refutation of each formula. Only necessity of the clauses is used. Thus $G_4$ separates the parameters on eight vertices.

For minimality, start with the empty graph on no vertices. From each representative of order $j$, adjoin a vertex with each of the $2^j$ possible neighbourhoods. For every extension the checker verifies a permutation to a listed graph of order $j+1$. The list sizes for orders one through seven are $1,2,4,11,34,156,1044$. Induction proves exhaustiveness without assuming any list is free of duplicates.

For each representative, the certificate gives a partition into $k$ parts. For $k>0$ we use the auxiliary graph of Chv\'atal and Hammer \cite{CH,FJ}. The certificate lists edges that cannot be coloured with $k-1$ colours under the following rule. Two disjoint edges $ab,cd$ must have different colours if both $ac$ and $bd$ are absent or if both $ad$ and $bc$ are absent. The weight inequalities above show why any cover would give a proper colouring by choosing a covering part for each listed edge. Exhaustive branching checks the obstruction. Thus $\tc=\tp$ throughout the lists.

Finally, a threshold subgraph cannot contain edges from different components, by the same weight argument. Both minima therefore add over disjoint unions. The last column now gives the stated gap.
\end{proof}

This raises the lower bound on the constant $c_1$ in \cite[p.~154]{EOZ} from $1/10$ to $3/20$. As in \cite[Lemma~2]{EOZ}, adding any number of dominating vertices preserves both minima for a graph with an edge. Put all edges incident to the new vertices in one part by giving those vertices sufficiently large weights there and sufficiently small weights elsewhere. Restricting back gives the reverse inequalities. For $k\ge1$, adding $k$ such vertices to the $q$ copies gives a $k$-connected graph on $20q+k$ vertices with gap $3q$. After fewer than $k$ vertex deletions, a dominating vertex survives and joins all remaining vertices. The normalized gap in this graph is $3q/(20q+k)$.

\clearpage
\section{Four exceptional deletions}
Write $D$ for the ten-vertex graph called $G_{10}$ in \cite[Example~1]{EOZ}. Our $G_{10}$ has twenty vertices. Each wing of $D$ has vertices $x_1,\ldots,x_6$ with edges $x_ix_j$ for $i+j\le7$, $i\ne j$. The wings have exactly two vertices in common, $x_2$ and $x_3$, and share the edge $x_2x_3$. The authors state that deleting either $x_1x_6$ gives $\tc=\tp=2$ and that every other single-edge deletion gives $\tc=\tp=3$.

\begin{proposition}\label{correct}
In either wing, deleting $x_2x_5$ or $x_3x_4$ also gives $\tc=\tp=2$. The other eleven deletions give $\tc=\tp=3$. The original values $\tc(D)=2$ and $\tp(D)=3$ hold.
\end{proposition}
\begin{proof}
Put the untouched wing in one part, including the shared edge. In the affected wing omit the shared edge and the deleted edge. Removing $x_1$ now leaves a two-edge star and isolated vertices. Restoring $x_1$ as a dominating vertex of this wing gives a threshold graph. For either of these deletions the two surviving $x_1x_6$ edges induce two disjoint edges, so one threshold graph cannot cover them.

The archive gives integer weights and incompatible edge sets for all seventeen deletions, as in Theorem~\ref{finite}. In particular, each of the eleven deletions has three pairwise incompatible edges. For $D$ itself, the wings give a cover. In a two-part partition the two $x_1x_6$ edges must lie in different parts. In each wing $x_2x_5$ and $x_3x_4$ are incompatible with the opposite wing's $x_1x_6$. Together they force $x_2x_3$ in their own part because $x_4x_5$ is absent. This forces the shared edge twice. A three-part partition is certified in the archive.
\end{proof}

\section{Scope and verification}
In 1995 Mahadev and Peled \cite[\S6.2]{MP} described the graph in their Figure~6.2 as the smallest then known with $\tc<\tp$. Theorem~\ref{finite} proves that eight vertices are necessary and sufficient. We claim no priority for the example. The leading constant for $F(n)$ and the growth rate for each fixed covering number above two remain undetermined here.

The archive contains Lean 4.28.0 proofs, certificates and a check log for Mathlib v4.28.0. The general proofs use only Lean's standard axioms. Finite certificate checks use \texttt{native\_decide}, which additionally trusts Lean's compiler. A separate Python checker in the archive also verified all three LRAT refutations by reverse unit propagation on the formulas exported from Lean.
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}\toprule
Result & Lean declarations (namespaces omitted)\\\midrule
Theorem~\ref{main} & \texttt{extremal}, \texttt{orderBounds}, \texttt{ratio\_unbounded}\\
Proposition~\ref{low} & \texttt{cover\_two}, \texttt{tc\_eq\_two}, \texttt{lower}, \texttt{square}\\
Lemmas~\ref{nest}--\ref{block} & \texttt{nested}, \texttt{falling}, \texttt{blocks}\\
Proposition~\ref{up}, Corollary~\ref{grid} & \texttt{engine}, \texttt{improved}, \texttt{atMostTwo}, \texttt{gridFinal}\\
Theorem~\ref{finite} & \texttt{impossible}, \texttt{exact2}--\texttt{exact10}, \texttt{seven}, \texttt{gap}\\
Dominating vertices & \texttt{coneC}, \texttt{coneP}, \texttt{survives}\\
Proposition~\ref{correct} & \texttt{wingDefinition}, \texttt{coverAll}, \texttt{lower}, \texttt{upper}, \texttt{partitionLower}\\\bottomrule
\end{tabular}
\end{center}

\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}


\begin{thebibliography}{9}\setlength{\itemsep}{1pt}
\bibitem{CH} V. Chv\'atal and P. L. Hammer, Aggregation of inequalities in integer programming, \emph{Ann. Discrete Math.} \textbf{1} (1977), 145--162.
\bibitem{EOZ} P. Erd\H{o}s, E. T. Ordman and Y. Zalcstein, Bounds on threshold dimension and disjoint threshold coverings, \emph{SIAM J. Algebraic Discrete Methods} \textbf{8} (1987), 151--154. \href{https://doi.org/10.1137/0608012}{doi:10.1137/0608012}.
\bibitem{FJ} M. C. Francis and D. Jacob, The lexicographic method for the threshold cover problem, \emph{Discrete Math.} \textbf{346} (2023), no.~6, 113364. \href{https://doi.org/10.1016/j.disc.2023.113364}{doi:10.1016/j.disc.2023.113364}.
\bibitem{MP} N. V. R. Mahadev and U. N. Peled, \emph{Threshold Graphs and Related Topics}, Ann. Discrete Math. \textbf{56}, North-Holland, Amsterdam, 1995, Chapter~6, 123--138. \href{https://doi.org/10.1016/S0167-5060(06)80008-7}{doi:10.1016/S0167-5060(06)80008-7}.
\end{thebibliography}
\end{document}